\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{accent}{HTML}{1E4E79}
\definecolor{warm}{HTML}{9E3A26}
\definecolor{sage}{HTML}{2E6B4F}
\definecolor{softblue}{HTML}{EBF2F7}
\definecolor{softwarm}{HTML}{F9ECE9}
\definecolor{softsage}{HTML}{EAF3EE}
\definecolor{softgray}{HTML}{F4F5F7}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=accent!80!black,urlcolor=blue!55!black]{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\hypersetup{
  pdftitle={Pebbling Schedules, Linear Independence and Polynomial Growth},
  pdfauthor={Sulaiman Appozai},
  pdfsubject={Graph pebbling, linear algebra, and formal verification}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\cart}{\mathbin{\square}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Occ}{\mathcal{H}}
\newcommand{\Alg}{\mathcal{A}}
\newcommand{\verification}[1]{\section*{Verification and disclosure}\begingroup\small #1 AI tools assisted with proof development, formalization, drafting, and checks. This preprint has not undergone external peer review.\par\endgroup}

\title{\bfseries Pebbling Schedules, Linear Independence\\and Polynomial Growth}
\author{Sulaiman Appozai\thanks{Email: \href{mailto:appozai@proton.me}{\texttt{appozai@proton.me}}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A \emph{pebbling schedule} on a finite simple undirected graph $G=(V,E)$ is a fixed finite ordered list $P$ of directed moves along actual edges of~$G$. Each schedule induces a two-component \emph{interface} $(D_P,\Delta_P)$, where $D_P\in\mathbb{Z}_{\ge 0}^V$ is the componentwise least enabling stock (the maximum prefix deficit over all prefixes including the empty prefix) and $\Delta_P\in\mathbb{Z}^V$ is the signed net inventory change (satisfying $\sum_{v\in V}\Delta_P(v)=-|P|$). We prove that $P$ executes legally from $C$ if and only if $C\ge D_P$, outputs $C+\Delta_P$, composes via $(D_{PQ},\Delta_{PQ})=(\max(D_P,(D_Q-\Delta_P)_+),\Delta_P+\Delta_Q)$, and equals another schedule's interface if and only if both agree in domain and output on every stock. We also establish the exact one-sided safe replacement rule, bridge $D_P$ with backward-pullback demands, and exhibit a constructive counterexample showing why unrestricted reserve cancellation fails under fixed stage words.

Our first main theorem lifts schedule interfaces to linear operators on the truncated occupation space $\Occ_M(K)$ over an \emph{arbitrary} field~$K$ (including $\mathbb{F}_2$, $\mathbb{Q}$, $\mathbb{R}$, and~$\mathbb{C}$), with basis $\{[C]:|C|\le M\}$ distinguishing the empty-stock state~$[0]$ from the zero vector~$0$. We prove that the truncated jump operators of all \emph{distinct} valid interfaces with $|D|\le M$ are linearly independent over~$K$: two finite linear combinations of schedules agree on mass at most~$M$ if and only if their grouped coefficients agree on every visible interface, downward subtraction on the finite demand poset reconstructs every visible coefficient directly from matrix entries, and any two schedules with distinct interfaces are first distinguished at the \emph{exact} mass cutoff $\min(|D_P|,|D_Q|)$.

Our second main theorem determines the exact asymptotic growth of the observable schedule quotient and its generated algebra. For any finite simple undirected graph~$G$ with at least one edge and $n$ nonisolated vertices (and separately for edgeless graphs, where only the identity remains), let $a_\ell$ count distinct interfaces realized by edge-valid words of \emph{exact} length~$\ell$, and let $\Alg_M(K)\subseteq\End_K(\Occ_M(K))$ be the unital subalgebra generated by single-edge truncated jump operators. We prove
\[
  a_\ell = \Theta_G(\ell^{2n-1}) \qquad\text{and}\qquad \dim_K \Alg_M(K) = \Theta_G(M^{2n})
\]
uniformly over every field~$K$, via an explicit four-stage construction (handling disconnected multi-component graphs) followed by injective alternating-edge padding. Every theorem, corollary, and concrete witness is formalized end-to-end in a standalone Lean~4.37.1 and Mathlib~v4.37.1 package (\texttt{PaperY3Audit}, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}) and cross-checked by an independent Python verifier covering all $1{,}927$ words through length~$4$ on $K_2$, $P_3$, and $K_3$.
\end{abstract}

\section{Introduction}\label{sec:intro}

In ordinary graph pebbling~\cite{chung1989,hurlbert1999} on a finite simple undirected graph $G=(V,E)$, a \emph{configuration} (or \emph{stock}) is a function $C\colon V\to\mathbb{Z}_{\ge 0}$, with total \emph{mass} $|C|=\sum_{v\in V}C(v)$. A single directed move $u\to v$ along an edge $uv\in E$ is legal on~$C$ if $C(u)\ge 2$; it subtracts~$2$ pebbles from~$u$ and adds~$1$ to~$v$. A \emph{schedule} is a fixed finite ordered list $P=[(u_1,v_1),\dots,(u_\ell,v_\ell)]$ of directed pairs along edges of~$G$ (allowing both orientations of every edge, repeated moves, and the empty list~$[]$).

When can one schedule be replaced by another inside a larger proof, computation, or linear operator expression? Two schedules with the same net change $\Delta_P=\Delta_Q$ can differ dramatically in the intermediate stock they require; conversely, distinct move lists can be completely indistinguishable on every initial board. This paper gives an exact, complete answer at three levels: combinatorial (exact interfaces), linear-algebraic (universal basis independence and sharp cutoffs over any field~$K$), and asymptotic (exact polynomial growth exponents).

\paragraph{Context and companion papers.}
The interface calculus complements existing treatments in this series while remaining strictly about fixed schedules and their jump operators:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \textbf{Relation to Paper~C2~\cite{paperC2}.} Paper~C2 uses recursive backward-pullback demands to characterize upward-closed orthant coverage (Boolean reachability) and joint mass--support spectra. Proposition~\ref{prop:backward-bridge} proves that our closed prefix-deficit formula agrees identically with backward pullback for every edge-valid schedule and terminal target~$d$. Whereas Paper~C2 studies Boolean coverage of upward orthants, the present paper studies \emph{exact equality of schedules and linear combinations of truncated jump operators} over arbitrary fields~$K$.
  \item \textbf{Relation to Paper~B21~\cite{paperB21}.} Paper~B21 develops the spectral and electrical theory of the real combinatorial graph Laplacian $L_G=D_G-A_G$ on Cartesian products. By contrast, for any existing directed edge $e=(u,v)$ ($uv\in E$) at cutoff $M\ge 2$, the jump operators $T_e$ studied here are nilpotent, nonsymmetric (in the standard basis, $T_e([2e_u])=[e_v]$ while $\langle 2e_u,T_e[e_v]\rangle=0$) shift-and-truncate operators on the bounded-mass occupation space $\Occ_M(K)$ over an arbitrary field~$K$ (for $M\le 1$ or nonedges, $T_e=0$), satisfying no Laplacian symmetry or spectral-theorem hypotheses.
  \item \textbf{Relation to Papers~D2~\cite{paperD2} and~R5~\cite{paperR5}.} Paper~D2 characterizes \emph{unrestricted} multi-target reachability via minimal-demand packings and stage-word allocations, and Paper~R5 uses unrestricted common-reserve cancellation (following~\cite{bccmw2005}) on trees. Proposition~\ref{prop:cancel-ce} shows that unrestricted reserve cancellation \emph{fails} for fixed stage words, explaining why fixed-schedule composition must retain the full interface $(D_P,\Delta_P)$.
\end{itemize}

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.40\textwidth}@{}}
\toprule
Result & Main statement & Lean module and key declarations \\
\midrule
Interface calculus (Thm.~\ref{thm:interface}) & Execution iff $C\ge D_P$; exact output $C+\Delta_P$; composition \& associativity & \texttt{Interface}: \texttt{execMoves\_eq\_some\_iff}, \texttt{scheduleInterface\_append} \\
Observational equiv.\ (Thm.~\ref{thm:obs-eq}) & Identical domains and outputs $\iff (D_P,\Delta_P)=(D_Q,\Delta_Q)$ & \texttt{Interface}: \texttt{observational\_equivalence\_\allowbreak iff\_interface\_eq} \\
Safe replacement \& bridge (Props.~\ref{prop:replace}, \ref{prop:backward-bridge}) & One-sided dominance for $b$; $D_P$ equals backward pullback & \texttt{Interface}: \texttt{safe\_schedule\_replacement}, \texttt{leastTraceRequirement\_\allowbreak eq\_backwardDemand} \\
Reserve cancellation (Prop.~\ref{prop:cancel-ce}) & On $C_4$, reserve removal breaks $\mathrm{HV}$ while $\mathrm{VH}$ still wins & \texttt{Witnesses}: \texttt{fixed\_stage\_reserve\_\allowbreak cancellation\_counterexample} \\
Linear independence (Thm.~\ref{thm:basis}) & Distinct valid interfaces with $|D|\le M$ are independent over~$K$ & \texttt{JumpOperators}: \texttt{interfaceOp\_\allowbreak linearIndependent}, \texttt{interfaceSum\_eq\_iff} \\
Poset reconstruction (Thm.~\ref{thm:recon}) & Downward subtraction recovers visible coefficients from entries & \texttt{JumpOperators}: \texttt{reconCoeff\_eq} \\
Sharp two-word cutoff (Thm.~\ref{thm:cutoff}) & Least $M$ distinguishing distinct $T_P,T_Q$ is $\min(|D_P|,|D_Q|)$ & \texttt{JumpOperators}: \texttt{sharp\_two\_schedule\_cutoff}, \texttt{first\_cutoff\_linearComb} \\
Polynomial growth (Thms.~\ref{thm:growth-edgeless}, \ref{thm:growth-upper}, \ref{thm:growth-lower}) & $a_\ell=\Theta_G(\ell^{2n-1})$ and $\dim_K\Alg_M(K)=\Theta_G(M^{2n})$ for $n\ge 2$ & \texttt{GrowthUpper}, \texttt{PolynomialGrowth}: \texttt{growthCount\_le\_poly}, \texttt{growthCount\_lower\_bound}, \texttt{finrank\_schedAlgebra\_\allowbreak lower\_bound} \\
\bottomrule
\end{tabular}
\caption{Summary of formal results in Paper~Y3. Every row is formalized end-to-end in Lean~4.37.1 with Mathlib~v4.37.1 (\texttt{PaperY3Audit}) over \texttt{SimpleGraph}, with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}.}
\label{tab:overview}
\end{table}

\paragraph{Organization.}
Section~\ref{sec:interfaces} develops the schedule interface calculus, observational equivalence, safe replacement, backward-demand equivalence, and the fixed-stage reserve cancellation counterexample. Section~\ref{sec:operators} introduces the truncated occupation space $\Occ_M(K)$ and proves universal linear independence, downward poset reconstruction, and the sharp $\min(|D_P|,|D_Q|)$ cutoff. Section~\ref{sec:growth} proves the exact polynomial growth exponents $a_\ell=\Theta_G(\ell^{2n-1})$ and $\dim_K\Alg_M(K)=\Theta_G(M^{2n})$, including edgeless and disconnected multi-component graphs. Section~\ref{sec:witnesses} collects concrete Lean-verified witnesses and independent Python checks.

\section{Schedule interface calculus}\label{sec:interfaces}

Throughout, $G=(V,E)$ is a finite simple undirected graph (possibly disconnected or edgeless). Write $0$ for the empty configuration, $e_v$ for the unit stock at~$v$, and $A\le B$ for the pointwise order $A(v)\le B(v)$ for all $v\in V$. A move list $P=[(u_1,v_1),\dots,(u_\ell,v_\ell)]$ is \emph{edge-valid} if $u_jv_j\in E$ for every $1\le j\le\ell$ (since $G$ is simple, $u_j\neq v_j$ automatically). Write $\mathrm{exec}_G(C,P)\in\mathrm{Config}(V)\cup\{\bot\}$ for sequential execution of~$P$ from~$C$, returning~$\bot$ if any move encounters an invalid edge or fewer than~$2$ pebbles at its source.

\begin{definition}[Prefix deficit and schedule interface]\label{def:interface}
For a single directed pair $e=(u,v)$ with $u\neq v$, define its signed change $\delta_e=-2e_u+e_v\in\mathbb{Z}^V$. For a finite list $P=[e_1,\dots,e_\ell]$, write $P_{<k}=[e_1,\dots,e_k]$ for its length-$k$ prefix ($0\le k\le\ell$), define its \emph{signed net change}
\[
  \Delta_P \;=\; \sum_{j=1}^{\ell}\delta_{e_j}\in\mathbb{Z}^V,
\]
and its \emph{componentwise least enabling stock}
\[
  D_P(v) \;=\; \max_{0\le k\le \ell}\,\bigl(-\Delta_{P_{<k}}(v)\bigr)_+ \qquad (v\in V),
\]
where $(x)_+=\max(x,0)$. The pair $\mathcal{I}(P)=(D_P,\Delta_P)$ is the \emph{interface} of~$P$. Given any two interfaces $I=(D_1,\Delta_1)$ and $J=(D_2,\Delta_2)$, define their \emph{composition} by
\[
  I\odot J \;=\; \bigl(\max\bigl(D_1,\,(D_2-\Delta_1)_+\bigr),\;\Delta_1+\Delta_2\bigr),
\]
applied coordinatewise. An abstract interface is a pair $I=(D,\Delta)\in\mathbb{N}^V\times\mathbb{Z}^V$; it is \emph{valid} if $D(v)+\Delta(v)\ge 0$ for every $v\in V$ and $\sum_{v\in V}\Delta(v)\le 0$.
\end{definition}

Including the empty prefix $k=0$ ensures $D_P(v)\ge 0$ for every~$v$ and $D_{[]}=0$. For every edge-valid list~$P$, each move reduces total mass by exactly~$1$, so $\sum_{v\in V}\Delta_P(v)=-|P|\le 0$. Moreover, $D_P$ satisfies $D_P(v)\le 2|P|$ coordinatewise, $|D_P|\le 2|P|$ globally, and $|\Delta_P(v)|\le 2|P|$ (indeed $-2|P|\le\Delta_P(v)\le |P|$), with $D_P(v)=0$ and $\Delta_P(v)=0$ on every vertex not incident to any move of~$P$.

\begin{theorem}[Exact execution and composition calculus]\label{thm:interface}
Let $G=(V,E)$ be a finite simple graph, and let $P,Q,R$ be edge-valid move lists on~$G$.
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item[\textup{(a)}] \emph{Enabling and output:} $\mathrm{exec}_G(C,P)=C'$ if and only if $C\ge D_P$ coordinatewise and $C'(v)=C(v)+\Delta_P(v)$ for every $v\in V$. In particular, $D_P$ legally executes~$P$, $\mathcal{I}(P)$ is valid, and $D_P$ is the unique componentwise minimum enabling stock of~$P$.
  \item[\textup{(b)}] \emph{Terminal lower bounds:} for any target vector $d\in\mathbb{Z}_{\ge 0}^V$, $\mathrm{exec}_G(C,P)$ succeeds and dominates~$d$ if and only if $C\ge \max(D_P,(d-\Delta_P)_+)$.
  \item[\textup{(c)}] \emph{Composition and associativity:} $\mathcal{I}([])=(0,0)$ is a two-sided identity on valid interfaces, $\mathcal{I}(P\mathbin{\Vert} Q)=\mathcal{I}(P)\odot\mathcal{I}(Q)$, and $(\mathcal{I}(P)\odot\mathcal{I}(Q))\odot\mathcal{I}(R)=\mathcal{I}(P)\odot(\mathcal{I}(Q)\odot\mathcal{I}(R))$.
  \item[\textup{(d)}] \emph{Repeated-edge batches:} for any edge $uv\in E$ and integer $m\ge 0$, the list $P=[(u,v)]^m$ has interface $(2me_u,\,-2me_u+me_v)$.
  \item[\textup{(e)}] \emph{Additive reserve lifting:} for any nonnegative reserve $B\in\mathbb{Z}_{\ge 0}^V$, if $\mathrm{exec}_G(C,P)=C'$, then $\mathrm{exec}_G(C+B,P)=C'+B$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), executing $P$ from~$C$ leaves stock $C(v)+\Delta_{P_{<k}}(v)$ after the first $k$ moves. Legality of all steps is equivalent to nonnegativity at every vertex and every prefix $0\le k\le |P|$: if $e_k=(u,v)$ runs with $C(u)+\Delta_{P_{<k-1}}(u)<2$, then the next prefix deficit satisfies $C(u)+\Delta_{P_{<k}}(u)<0$; conversely, nonnegativity after step~$k$ forces stock at least~$2$ before step~$k$ since $u\neq v$. By Definition~\ref{def:interface}, this condition is exactly $C\ge D_P$, and telescoping yields $C'=C+\Delta_P$. Part~(b) adds $C+\Delta_P\ge d$. For~(c), $P\mathbin{\Vert}Q$ runs on~$C$ if and only if $C\ge D_P$ and $C+\Delta_P\ge D_Q$, i.e., $C\ge\max(D_P,(D_Q-\Delta_P)_+)$, leaving output $C+\Delta_P+\Delta_Q$; associativity follows from $(P\mathbin{\Vert}Q)\mathbin{\Vert}R=P\mathbin{\Vert}(Q\mathbin{\Vert}R)$. Parts~(d) and~(e) follow directly by evaluating prefix deficits and adding~$B\ge 0$ coordinatewise.
\end{proof}

\begin{figure}[tp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  box/.style={draw=accent,rounded corners=3pt,fill=softblue,minimum height=0.95cm,inner xsep=6pt,font=\footnotesize},
  wbox/.style={draw=warm,rounded corners=3pt,fill=softwarm,minimum height=0.95cm,inner xsep=6pt,font=\footnotesize},
  gbox/.style={draw=sage,rounded corners=3pt,fill=softsage,minimum height=0.95cm,inner xsep=6pt,font=\footnotesize}
]
  \node[box] (in) {$C\ge D_P$};
  \node[wbox,right=0.65cm of in] (p) {$P$: $(D_P,\Delta_P)$};
  \node[box,right=0.65cm of p] (mid) {$C+\Delta_P\ge D_Q$};
  \node[wbox,right=0.65cm of mid] (q) {$Q$: $(D_Q,\Delta_Q)$};
  \node[gbox,right=0.65cm of q] (out) {$C+\Delta_P+\Delta_Q$};

  \draw[->,thick,accent] (in) -- (p);
  \draw[->,thick,accent] (p) -- (mid);
  \draw[->,thick,warm] (mid) -- (q);
  \draw[->,thick,sage] (q) -- (out);

  \node[draw=ink!30,rounded corners=3pt,fill=softgray,below=0.85cm of mid,inner sep=6pt,font=\footnotesize] (comp)
    {$\mathcal{I}(P\mathbin{\Vert}Q) \;=\; \bigl(\max\bigl(D_P,\,(D_Q-\Delta_P)_+\bigr),\;\Delta_P+\Delta_Q\bigr)$};

  \draw[->,dashed,ink!60] (p.south) -- ++(0,-0.4) -| ([xshift=-1.1cm]comp.north);
  \draw[->,dashed,ink!60] (q.south) -- ++(0,-0.4) -| ([xshift=1.1cm]comp.north);
\end{tikzpicture}
\caption{Exact schedule interface composition (Theorem~\ref{thm:interface}(c)). The enabling stock of $P\mathbin{\Vert}Q$ pulls $D_Q$ backward through $\Delta_P$ and takes the pointwise maximum with~$D_P$; net changes add componentwise.}
\label{fig:compose}
\end{figure}

\begin{theorem}[Observational equivalence]\label{thm:obs-eq}
Two edge-valid schedules $P,Q$ on~$G$ have identical enabled domains and produce identical final configurations on every enabled stock $C\in\mathbb{Z}_{\ge 0}^V$ if and only if $\mathcal{I}(P)=\mathcal{I}(Q)$.
\end{theorem}

\begin{proof}
Sufficiency is immediate from Theorem~\ref{thm:interface}(a). For necessity, since $Q$ runs on $D_Q$, so does~$P$, forcing $D_P\le D_Q$; symmetrically $D_Q\le D_P$, so $D_P=D_Q$. Evaluating both schedules on $C=\max(D_P,D_Q)$ yields $C+\Delta_P=C+\Delta_Q$, hence $\Delta_P=\Delta_Q$.
\end{proof}

\begin{proposition}[One-sided safe replacement]\label{prop:replace}
If $P,Q$ are edge-valid schedules on~$G$ with $D_P\le D_Q$ and $\Delta_Q\le\Delta_P$ coordinatewise, then for every initial stock $C$ and terminal lower bound $b$, whenever $Q$ succeeds from~$C$ to dominate~$b$, so does~$P$.
\end{proposition}

\begin{proof}
From $C\ge D_Q\ge D_P$, Theorem~\ref{thm:interface}(a) executes~$P$ legally and yields $C+\Delta_P\ge C+\Delta_Q\ge b$.
\end{proof}

\begin{proposition}[Agreement with backward-pullback demands]\label{prop:backward-bridge}
For a move $e=(u,v)$ and demand $d\in\mathbb{Z}_{\ge 0}^V$, define the backward step $(\mathrm{rev}_e(d))(u)=\max(2,d(u)+2)$, $(\mathrm{rev}_e(d))(v)=(d(v)-1)_+$, and $(\mathrm{rev}_e(d))(w)=d(w)$ otherwise. Define $\mathrm{bd}([],d)=d$ and $\mathrm{bd}(e::R,d)=\mathrm{rev}_e(\mathrm{bd}(R,d))$. Then for every edge-valid schedule $P$ and every $d\in\mathbb{Z}_{\ge 0}^V$,
\[
  \max\bigl(D_P,(d-\Delta_P)_+\bigr) \;=\; \mathrm{bd}(P,d),
\]
and in particular $D_P=\mathrm{bd}(P,0)$.
\end{proposition}

\begin{proof}
Backward induction shows $\mathrm{exec}_G(C,P)$ succeeds and dominates~$d$ if and only if $C\ge\mathrm{bd}(P,d)$. Comparing with Theorem~\ref{thm:interface}(b) and applying antisymmetry of the pointwise order gives equality. Setting $d=0$ and using $D_P+\Delta_P\ge 0$ gives $D_P=\mathrm{bd}(P,0)$.
\end{proof}

\begin{remark}[Role of edge validity]
The hypothesis that every move in~$P$ lies in~$E$ is essential. On $P_3$ with edges $0\text{--}1\text{--}2$, the non-edge list $P=[(0,2)]$ has formal prefix demand $D_P=(2,0,0)$, yet $\mathrm{exec}_{P_3}((2,0,0),[(0,2)])=\bot$.
\end{remark}

\begin{proposition}[Failure of reserve cancellation for fixed stage words]\label{prop:cancel-ce}
Let $C_4=K_2\cart K_2$ have vertex set $\{0,1,2,3\}$ with horizontal edges $H=\{01,23\}$ and vertical edges $V=\{02,13\}$. Consider initial stock $c=(0,2,0,2)$, terminal target $d=(0,0,1,1)$, and common reserve $b=(0,0,0,1)\le\min(c,d)$.
\begin{enumerate}\setlength{\itemsep}{1pt}
  \item[\textup{(a)}] Before cancelling~$b$, the $\mathrm{HV}$-schedule $[(3,2)]\mathbin{\Vert}[(1,3)]$ executes legally and ends at~$d$.
  \item[\textup{(b)}] After cancelling~$b$ to $c'=(0,2,0,1)$ and $d'=(0,0,1,0)$, \emph{no} $\mathrm{HV}$-schedule (with arbitrary empty or nonempty stages) reaches a stock dominating~$d'$.
  \item[\textup{(c)}] On the unrestricted graph $C_4$, the $\mathrm{VH}$-schedule $[(1,3),(3,2)]$ still reaches~$d'$ from~$c'$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) sends $3\to 2$ (yielding $(0,2,1,0)$) and then $1\to 3$ (yielding $(0,0,1,1)=d$). For~(b), in the horizontal stage from $c'=(0,2,0,1)$, vertex~$2$ is empty and vertex~$3$ has stock~$1$, so no move on $23$ can fire; the only possible move is $1\to 0$, producing $(1,0,0,1)$, after which every vertex has stock at most~$1$ and no further move executes. Thus the vertical stage starts either from $(1,0,0,1)$ (where no vertical move is legal, leaving vertex~$2$ empty) or from $(0,2,0,1)$ (where the vertical subgraph disconnects $\{0,2\}$ from $\{1,3\}$, preserving $C(0)+C(2)=0$, so vertex~$2$ remains empty). For~(c), $1\to 3$ yields $(0,0,0,2)$ and $3\to 2$ yields $(0,0,1,0)=d'$.
\end{proof}

\section{Truncated jump operators and universal linear independence}\label{sec:operators}

Fix a finite simple graph $G=(V,E)$, an arbitrary field~$K$ (of any characteristic, including $\mathbb{F}_2$, $\mathbb{Q}$, $\mathbb{R}$, and~$\mathbb{C}$), and a mass cutoff $M\in\mathbb{N}$. Let $\Omega_M=\{C\in\mathbb{Z}_{\ge 0}^V:|C|\le M\}$ be the finite set of bounded configurations, and let $\Occ_M(K)=K^{\Omega_M}$ be the $K$-vector space with standard basis $\{[C]:C\in\Omega_M\}$. The empty-stock configuration $0\in\Omega_M$ is always included for every $M\ge 0$, and its basis vector $[0]\in\Occ_M(K)$ is nonzero ($[0]\neq 0$).

For each directed pair $e=(u,v)$, define the linear \emph{truncated jump operator} $T_e\in\End_K(\Occ_M(K))$ on basis vectors by
\[
  T_e([C]) \;=\; \begin{cases}
    [C+\delta_e] & \text{if } uv\in E \text{ and } C(u)\ge 2,\\
    0 & \text{otherwise},
  \end{cases}
\]
extended $K$-linearly. Since every legal move drops mass by~$1$, $C+\delta_e\in\Omega_M$ automatically. For any finite schedule $P=[e_1,\dots,e_\ell]$, define $T_P=T_{e_\ell}\circ\cdots\circ T_{e_1}$ (with $T_{[]}=\mathrm{id}$). By induction on~$|P|$, $T_P([C])=[\mathrm{exec}_G(C,P)]$ when execution succeeds and $T_P([C])=0$ when execution fails (including illegal intermediate moves), and composition satisfies $T_{P\mathbin{\Vert}Q}=T_Q\circ T_P$.

Similarly, for any valid interface $I=(D,\Delta)$, define $T_I\in\End_K(\Occ_M(K))$ by $T_I([C])=[C+\Delta]$ if $C\ge D$ and $0$ otherwise. Because $D+\Delta\ge 0$ and $\sum_v\Delta(v)\le 0$, $C\ge D$ implies $C+\Delta\ge 0$ and $|C+\Delta|\le |C|\le M$. For every edge-valid schedule~$P$, Theorem~\ref{thm:interface}(a) gives $T_P=T_{\mathcal{I}(P)}$. Its matrix entry at row~$R$ and column~$C$ is
\begin{equation}\label{eq:matrix-entry}
  \langle R,\, T_I[C]\rangle \;=\; \begin{cases}
    1 & \text{if } C\ge D \text{ and } R = C+\Delta,\\
    0 & \text{otherwise}.
  \end{cases}
\end{equation}
In particular, $T_I=0$ whenever $M<|D|$, and $T_I\neq 0$ whenever $|D|\le M$ (witnessed at $C=D$).

\begin{figure}[tp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  cell/.style={draw=ink!35,minimum width=1.1cm,minimum height=0.55cm,font=\scriptsize}
]
  \draw[fill=softblue,draw=accent,thick,rounded corners=2pt] (0,0) rectangle (2.6,2.1);
  \draw[fill=softwarm,draw=warm,thick,rounded corners=2pt] (2.8,0) rectangle (5.4,2.1);
  \node[font=\small\bfseries,accent] at (1.3,1.72) {shift $\Delta_1$};
  \node[font=\small\bfseries,warm] at (4.1,1.72) {shift $\Delta_2$};
  \node[font=\scriptsize,align=center] at (1.3,0.92) {poset block\\$D\le C$};
  \node[font=\scriptsize,align=center] at (4.1,0.92) {disjoint\\positions};
  \node[font=\footnotesize] at (2.7,-0.4) {(a) Distinct shifts occupy disjoint entries};

  \begin{scope}[xshift=6.8cm]
    \draw[fill=softgray,draw=ink!40,rounded corners=2pt] (0,-0.1) rectangle (5.0,2.25);
    \node[font=\scriptsize,ink!75] at (2.5,1.95) {entry at $(C+\Delta,C)=\sum_{D\le C}c_D$};
    \node[draw=sage,fill=softsage,rounded corners=2pt,font=\scriptsize,inner sep=4pt] (d0) at (2.5,0.40) {$D_1$ (minimal mass): $c_{D_1}$};
    \node[draw=accent,fill=softblue,rounded corners=2pt,font=\scriptsize,inner sep=4pt] (d1) at (1.20,1.25) {$D_2\not\le D_1$};
    \node[draw=accent,fill=softblue,rounded corners=2pt,font=\scriptsize,inner sep=4pt] (d2) at (3.80,1.25) {$D_3\ge D_1$};
    \draw[->,thick,ink!60] (d0) -- (d2);
    \node[font=\footnotesize] at (2.5,-0.5) {(b) Evaluation at $C=D_1$ isolates $c_{D_1}$};
  \end{scope}
\end{tikzpicture}
\caption{Proof architecture of Theorem~\ref{thm:basis}. Matrix entries for distinct shifts~$\Delta$ never overlap; within a fixed shift block, choosing a nonzero term of minimal demand mass~$|D_1|$ isolates its single coefficient~$c_{D_1}$ over every field~$K$.}
\label{fig:basis}
\end{figure}

\begin{theorem}[Universal linear independence]\label{thm:basis}
Let $K$ be any field, $M\in\mathbb{N}$, and $S\subseteq\mathbb{N}^V\times\mathbb{Z}^V$ be any finite set of distinct valid interfaces on~$V$ satisfying $|D|\le M$ for every $(D,\Delta)\in S$. Then $\{T_I:I\in S\}$ is linearly independent in $\End_K(\Occ_M(K))$.
\end{theorem}

\begin{proof}
Suppose $\sum_{I\in S}c_I T_I=0$ with $c_I\in K$, and assume for contradiction that $T=\{I\in S:c_I\neq 0\}$ is nonempty. Fix $I_0=(D_0,\Delta_0)\in T$, restrict to $T_{\Delta_0}=\{(D,\Delta)\in T:\Delta=\Delta_0\}$, and choose $I_1=(D_1,\Delta_0)\in T_{\Delta_0}$ minimizing the total demand mass~$|D_1|$. Since $|D_1|\le M$ and $I_1$ is valid, both $C_1=D_1$ and $R_1=D_1+\Delta_0$ lie in~$\Omega_M$. Evaluate the matrix entry at $(R_1,C_1)$ using~\eqref{eq:matrix-entry}:
\[
  0 \;=\; \sum_{I\in S} c_I\,\langle R_1,\, T_I[C_1]\rangle.
\]
A term $I=(D,\Delta)\in S$ contributes a nonzero value only if $c_I\neq 0$ (so $I\in T$), $D\le D_1$, and $D_1+\Delta=R_1=D_1+\Delta_0$ (forcing $\Delta=\Delta_0$, hence $I\in T_{\Delta_0}$). By minimality of $|D_1|$ on~$T_{\Delta_0}$, we have $|D_1|\le |D|$. Combined with the pointwise inequality $D\le D_1$ on the finite set~$V$, this forces $D=D_1$, and thus $I=I_1$. Therefore the entire sum collapses to $c_{I_1}\cdot 1=0$, contradicting $c_{I_1}\neq 0$.
\end{proof}

Note that the argument uses no division and no characteristic assumption: it holds identically over $\mathbb{F}_2$, $\mathbb{Q}$, $\mathbb{R}$, $\mathbb{C}$, and in fact any commutative ring (in particular any field~$K$).

\begin{corollary}[Unique interface expansion]\label{cor:coeff-eq}
Let $S$ be a finite set of distinct valid interfaces with $|D|\le M$ for all $(D,\Delta)\in S$, and let $c,d\colon S\to K$. Then $\sum_{I\in S}c_I T_I=\sum_{I\in S}d_I T_I$ in $\End_K(\Occ_M(K))$ if and only if $c_I=d_I$ for every $I\in S$.
\end{corollary}

\begin{theorem}[Downward subtraction reconstruction]\label{thm:recon}
Fix a shift $\Delta\in\mathbb{Z}^V$ with $\sum_{v\in V}\Delta(v)\le 0$, and let $T=\sum_{I\in S}c_I T_I\in\End_K(\Occ_M(K))$ where every $I=(D_I,\Delta)\in S$ is valid with $|D_I|\le M$. For each $D\in\Omega_M$ with $D+\Delta\ge 0$, define recursively in increasing total mass~$|D|$:
\[
  \widehat{c}(D) \;=\; \langle D+\Delta,\, T[D]\rangle \;-\;
  \sum_{\substack{C\in\Omega_M:\; C\le D,\; C\neq D,\\ C+\Delta\ge 0}} \widehat{c}(C).
\]
Then $\widehat{c}(D)=c_{(D,\Delta)}$ if $(D,\Delta)\in S$ and $\widehat{c}(D)=0$ otherwise.
\end{theorem}

\begin{proof}
Strict inequality $C\le D$ with $C\neq D$ implies $|C|<|D|$, so the recursion is well founded. For valid $D$ with $|D|\le M$ and $D+\Delta\ge 0$,~\eqref{eq:matrix-entry} gives $\langle D+\Delta,T[D]\rangle=\sum_{I\in S,\,D_I\le D}c_I$. By strong induction on~$|D|$, the subtracted sum equals $\sum_{I\in S,\,D_I\le D,\,D_I\neq D}c_I$. Their difference leaves exactly the term $D_I=D$, if present, and~$0$ otherwise.
\end{proof}

\begin{theorem}[Sharp cutoff for linear combinations and pairs]\label{thm:cutoff}
Let $K$ be any field.
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item[\textup{(a)}] Let $S$ be a finite set of distinct valid interfaces and $c\colon S\to K$ be not identically zero. Put $m_0=\min\{|D|:(D,\Delta)\in S,\,c_{(D,\Delta)}\neq 0\}$. Then $\sum_{I\in S}c_I T_I=0$ in $\End_K(\Occ_M(K))$ for every $M<m_0$, and $\sum_{I\in S}c_I T_I\neq 0$ at $M=m_0$.
  \item[\textup{(b)}] For any two edge-valid schedules $P,Q$ on~$G$ with $\mathcal{I}(P)\neq\mathcal{I}(Q)$, the least mass cutoff $M\in\mathbb{N}$ distinguishing $T_P$ and $T_Q$ is \emph{exact}:
  \[
    m_0 \;=\; \min(|D_P|,|D_Q|).
  \]
  Specifically, for every $M<m_0$ both $T_P=0$ and $T_Q=0$, while at $M=m_0$ we have $T_P\neq T_Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(a), if $M<m_0$ then every interface with nonzero coefficient satisfies $|D|>M$ and hence vanishes. At $M=m_0$, dropping terms with $|D|>m_0$ leaves a nonempty linear combination of distinct visible valid interfaces, which cannot vanish by Theorem~\ref{thm:basis}. Part~(b) follows by applying~(a) to $T_P-T_Q$ (or directly by noting that if $|D_P|=|D_Q|=m_0$ both remain visible and distinct, while if $|D_P|<|D_Q|$ then $T_Q=0$ and $T_P\neq 0$ at $M=m_0$). This handles equal masses, incomparable demands, and the empty schedule $[]$ (where $|D_{[]}|=0$, so $m_0=0$ distinguishes $[]$ from every nonempty schedule via the empty-stock state~$[0]$).
\end{proof}

Finally, let $\Alg_M(K)\subseteq\End_K(\Occ_M(K))$ be the unital $K$-subalgebra generated by $\{T_{(u,v)}:uv\in E\}$. Because products of single-edge operators compose by concatenation ($T_Q\circ T_P=T_{P\mathbin{\Vert}Q}$), with illegal intermediate moves producing~$0$, the underlying $K$-vector space of $\Alg_M(K)$ equals the $K$-linear span of $\{T_P:P\text{ edge-valid on }G\}$.

\section{Exact polynomial growth exponents}\label{sec:growth}

For a finite simple undirected graph $G=(V,E)$, let $V_{\mathrm{ni}}=\{v\in V:\exists w,\,vw\in E\}$ be its set of nonisolated vertices and let $n=|V_{\mathrm{ni}}|$. For each $\ell\in\mathbb{N}$, let $\mathcal{I}_\ell(G)=\{\mathcal{I}(P):P\text{ edge-valid on }G,\,|P|=\ell\}$ and put $a_\ell=|\mathcal{I}_\ell(G)|$.

\begin{theorem}[Edgeless case]\label{thm:growth-edgeless}
If $G$ has no edges ($n=0$), then $a_0=1$, $a_\ell=0$ for all $\ell\ge 1$, and $\dim_K\Alg_M(K)=1$ for every field~$K$ and every $M\in\mathbb{N}$ (only scalar multiples of the identity remain).
\end{theorem}

Now assume $G$ has at least one edge. Since $G$ is simple, every edge has two distinct endpoints, so $n\ge 2$.

\begin{theorem}[Polynomial upper bounds]\label{thm:growth-upper}
For every finite simple graph $G$ with at least one edge ($n=|V_{\mathrm{ni}}|\ge 2$), every $\ell,M\in\mathbb{N}$, and every field~$K$:
\[
  a_\ell \;\le\; (2\ell+1)^n (4\ell+1)^{n-1}
  \qquad\text{and}\qquad
  \dim_K\Alg_M(K) \;\le\; (M+1)(2M+1)^n(4M+1)^{n-1}.
\]
\end{theorem}

\begin{proof}
Isolated vertices always satisfy $D_P(v)=0$ and $\Delta_P(v)=0$. For $|P|=\ell$ and every $v\in V_{\mathrm{ni}}$, we have $0\le D_P(v)\le 2\ell$ and $-2\ell\le\Delta_P(v)\le\ell\le 2\ell$ (at most $4\ell+1$ values). Fix one vertex $v_0\in V_{\mathrm{ni}}$; the identity $\sum_{v\in V_{\mathrm{ni}}}\Delta_P(v)=-\ell$ determines $\Delta_P(v_0)$ from the remaining $n-1$ coordinates. Thus $(D_P,\Delta_P)$ embeds into $\{0,\dots,2\ell\}^n\times\{0,\dots,4\ell\}^{n-1}$, proving the bound on~$a_\ell$. For $\Alg_M(K)$, every edge-valid schedule of length $|P|>M$ vanishes identically on~$\Omega_M$ since each move consumes one unit of mass. Hence $\Alg_M(K)$ is spanned by $\bigcup_{\ell=0}^M\{T_I:I\in\mathcal{I}_\ell(G)\}$, giving $\dim_K\Alg_M(K)\le\sum_{\ell=0}^M a_\ell\le (M+1)(2M+1)^n(4M+1)^{n-1}$.
\end{proof}

To prove the matching lower bounds for \emph{every} large length~$\ell$ (including disconnected multi-component graphs), we first record the alternating-edge padding lemma.

\begin{lemma}[Injective alternating-edge padding]\label{lem:altpad}
Let $ab\in E$, and for $k\in\mathbb{N}$ let $P_k$ be the length-$k$ alternating schedule $[(a,b),(b,a),(a,b),\dots]$.
\begin{enumerate}\setlength{\itemsep}{1pt}
  \item[\textup{(a)}] From its minimal enabling stock $D_{P_k}$, the schedule $P_k$ leaves final stock $0$ if $k=0$, $e_b$ if $k$ is odd, and $e_a$ if $k\ge 2$ is even. In particular, $D_{P_k}(w)+\Delta_{P_k}(w)\le \mathbf{1}_{w\in\{a,b\}}$ for all $w\in V$.
  \item[\textup{(b)}] For any edge-valid schedule $W$ satisfying $D_W(a)\ge 1$ and $D_W(b)\ge 1$, we have $D_{P_k\mathbin{\Vert}W}=D_W-\Delta_{P_k}$ and $\Delta_{P_k\mathbin{\Vert}W}=\Delta_{P_k}+\Delta_W$. Consequently, prepending $P_k$ is injective on interfaces whose enabling stock is positive on $\{a,b\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) follows by induction on~$k$ using Theorem~\ref{thm:interface}(c). For $k=0$ the residual is~$0$, and for $k=1$, $P_1=[(a,b)]$ has $D_{P_1}=2e_a$, $\Delta_{P_1}=-2e_a+e_b$, and residual~$e_b$. For $P_{k+1}=[(a,b)]\mathbin{\Vert}Q_k$ with $k\ge 1$ (where $Q_k$ starts with $(b,a)$, so $D_{Q_k}(b)\ge 2$), composition yields $D_{P_{k+1}}(a)=D_{Q_k}(a)+2$, $D_{P_{k+1}}(b)=D_{Q_k}(b)-1$, and $0$ elsewhere; adding $\Delta_{[(a,b)]}+\Delta_{Q_k}$ cancels the $+2$ and $-1$ exactly, so the residual equals that of~$Q_k$. For~(b), the inequality $D_{P_k}(w)+\Delta_{P_k}(w)\le D_W(w)$ holds for every~$w\in V$ (it is $\le 1\le D_W(w)$ on $\{a,b\}$ and $0\le D_W(w)$ elsewhere), so $\max(D_{P_k},D_W-\Delta_{P_k})=D_W-\Delta_{P_k}$, from which $(D_W,\Delta_W)$ is uniquely recovered.
\end{proof}

\begin{figure}[tp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  vtx/.style={circle,draw=accent,fill=softblue,minimum size=0.62cm,inner sep=0pt,font=\scriptsize\bfseries},
  hub/.style={circle,draw=warm,fill=softwarm,minimum size=0.62cm,inner sep=0pt,font=\scriptsize\bfseries},
  blk/.style={draw=ink!35,rounded corners=3pt,fill=softgray,minimum height=0.85cm,inner xsep=6pt,font=\scriptsize,align=center}
]
  \node[blk,fill=softsage,draw=sage] (pad) {Prefix padding\\$P_{\ell-\ell_0}$\\(length $\ell-\ell_0$)};
  \node[blk,fill=softblue,draw=accent,right=0.6cm of pad] (s1) {Stage 1: $S_1(x)$\\$\tilde{x}_i\in[H4^iL,\,H4^iL+L)$\\recovers $x$ from $D$};
  \node[blk,fill=softwarm,draw=warm,right=0.6cm of s1] (s2) {Stage 2: $S_2$\\hub distribution\\leaves $\ge 2nL$ on $V_{\mathrm{ni}}$};
  \node[blk,fill=softblue,draw=accent,right=0.6cm of s2] (s3) {Stage 3: $S_3(y)$\\$0\le y_k<L$\\recovers $y$ from $\Delta$};

  \draw[->,thick,ink!65] (pad) -- (s1);
  \draw[->,thick,ink!65] (s1) -- (s2);
  \draw[->,thick,ink!65] (s2) -- (s3);

  \begin{scope}[yshift=-1.95cm,xshift=2.2cm]
    \node[hub] (u0) at (0,0) {$0$};
    \node[vtx] (u1) at (1.8,0) {$1$};
    \draw[->,accent,thick,bend left=18] (u0) to node[above,font=\tiny]{$x_0, y_0$} (u1);
    \draw[->,warm,thick,bend left=18] (u1) to node[below,font=\tiny]{$x_1, y_1$} (u0);
    \node[font=\tiny,ink!70] at (0.9,-0.72) {component $C_1$ (hub $0$)};

    \node[hub] (u2) at (4.4,0) {$2$};
    \node[vtx] (u3) at (6.2,0) {$3$};
    \draw[->,accent,thick,bend left=18] (u2) to node[above,font=\tiny]{$x_2, y_2$} (u3);
    \draw[->,warm,thick,bend left=18] (u3) to node[below,font=\tiny]{$x_3, y_3$} (u2);
    \node[font=\tiny,ink!70] at (5.3,-0.72) {component $C_2$ (hub $2$)};

    \node[font=\footnotesize,ink!80] at (3.1,-1.18) {Example: $G=K_2\sqcup K_2$ ($n=4$): $a_\ell=\Theta(\ell^7)$, $\dim_K\Alg_M(K)=\Theta(M^8)$};
  \end{scope}
\end{tikzpicture}
\caption{Four-stage lower-bound architecture of Theorem~\ref{thm:growth-lower} illustrated on the disconnected graph $K_2\sqcup K_2$. Stage~1 fixes~$D>0$ on all nonisolated vertices; Stages~2 and~3 leave~$D$ unchanged while encoding $y$ in~$\Delta$; alternating-edge padding adjusts to any prescribed large length~$\ell$ injectively.}
\label{fig:four-stage}
\end{figure}

\begin{theorem}[Exact polynomial lower bounds]\label{thm:growth-lower}
Let $G=(V,E)$ be a finite simple undirected graph with at least one edge and $n=|V_{\mathrm{ni}}|\ge 2$. Set
\[
  H \;=\; 2n^2 2^n \qquad\text{and}\qquad C_G \;=\; (H+1)4^n + 2n^2 2^n + n.
\]
Then:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item[\textup{(a)}] For every integer $\ell\ge C_G$,
  \[
    (C_G+1)(2C_G)^{2n-1}\,a_\ell \;\ge\; \ell^{2n-1}.
  \]
  \item[\textup{(b)}] For every field~$K$ and every integer $M\ge 4C_G$,
  \[
    (C_G+1)(16C_G)^{2n}\,\dim_K\Alg_M(K) \;\ge\; M^{2n}.
  \]
\end{enumerate}
Together with Theorem~\ref{thm:growth-upper}, $a_\ell=\Theta_G(\ell^{2n-1})$ and $\dim_K\Alg_M(K)=\Theta_G(M^{2n})$ uniformly over every field~$K$.
\end{theorem}

\begin{proof}
Index $V_{\mathrm{ni}}$ arbitrarily as $\{v_0,\dots,v_{n-1}\}$, and for each $i$ pick one neighbor $v_{f(i)}$ of~$v_i$. Fix $L\ge 1$. For each parameter pair $(x,y)\in\{0,\dots,L-1\}^n\times\{0,\dots,L-1\}^n$, set $\tilde{x}_i=H4^iL+x_i\in[H4^iL,H4^iL+L)$ and build $W(x,y)=S_1(x)\mathbin{\Vert}S_2\mathbin{\Vert}S_3(y)$ as follows.

\emph{Stage~1 (triangular geometric blocks).} In order $i=0,\dots,n-1$, execute $\tilde{x}_i$ moves from $v_i$ to $v_{f(i)}$. Since $\sum_{j<i}\tilde{x}_j<H4^iL\le\tilde{x}_i$ (using $2(4^i-1)/3<4^i$), the minimum inventory at~$v_i$ is first attained at the end of block~$i$ (and need not be unique if later blocks leave it unchanged), giving
\[
  D_{S_1(x)}(v_i) \;=\; 2\tilde{x}_i - \sum_{\substack{j<i\\f(j)=i}}\tilde{x}_j \;>\; 0 \qquad (0\le i<n).
\]
After $S_1(x)$ runs from $D_{S_1(x)}$, vertex~$v_i$ holds $\sum_{j>i,\,f(j)=i}\tilde{x}_j$ pebbles. Moreover, $|S_1(x)|=\sum_i\tilde{x}_i\le (H+1)4^n L$.

\emph{Stage~2 (componentwise hub distribution).} For each connected component~$C$ of~$G$ meeting~$V_{\mathrm{ni}}$, let $m_C$ be the largest index~$i$ with $v_i\in C$, and set $h_C=v_{f(m_C)}\in C$. Because $v_{m_C}$ and $h_C$ are distinct neighbors in~$C$, maximality forces $f(m_C)<m_C$; hence at the end of Stage~1, $h_C$ holds at least $\tilde{x}_{m_C}\ge HL$ pebbles. For every $w\in C\setminus\{h_C\}$, pick a simple path of length $d\le n-1$ from $h_C$ to~$w$ and append the path-delivery word sending $2nL$ pebbles to~$w$ (consuming $2nL\cdot 2^d$ at~$h_C$ and $0$ at all other vertices, with total length $2nL(2^d-1)$). Across all vertices of~$V_{\mathrm{ni}}$, the total demand at any hub $h_C$ is at most $(n+1)\cdot 2nL\cdot 2^{n-1}\le 2n^2 2^n L=HL$, so $S_2$ executes legally without raising the initial demand, leaves at least $2nL$ pebbles at every $w\in V_{\mathrm{ni}}$, and has length at most $2n^2 2^n L$.

\emph{Stage~3 (rationally independent edge shifts).} In each active component~$C$, pick a root edge $u_Cv_C$ and assign the two opposite directed edges $(u_C,v_C)$ and $(v_C,u_C)$ to $u_C$ and~$v_C$. For every remaining vertex $w\in C\setminus\{u_C,v_C\}$, choose a parent $p(w)$ on a shortest path from $u_C$ to~$w$ (so $\mathrm{dist}(u_C,p(w))<\mathrm{dist}(u_C,w)$) and assign $(p(w),w)$. Append $y_k$ copies of the edge assigned to~$v_k$ for $k=0,\dots,n-1$. Total length is at most $nL$, so each vertex spends at most $2nL$ pebbles---completely covered by Stage~2 even ignoring arrivals. Thus $D_{W(x,y)}=D_{S_1(x)}>0$ on~$V_{\mathrm{ni}}$, and $|W(x,y)|\le C_G L$.

\emph{Injectivity.} From $\mathcal{I}(W(x,y))=(D,\Delta)$, solving the triangular system for $D_{S_1(x)}$ in increasing order $i=0,\dots,n-1$ uniquely recovers $\tilde{x}$ (hence~$x$). Subtracting the now known shifts $\Delta_{S_1(x)}$ and $\Delta_{S_2}$ recovers $\Delta_{S_3(y)}$. Assigning score~$0$ to $\{u_C,v_C\}$ and $\mathrm{dist}(u_C,w)$ to every other $w\in C$, downward induction on score uniquely recovers each non-root $y_w$: every other assigned edge incident to~$w$ points to a child $c$ of~$w$ of strictly larger score, so $\Delta_{S_3(y)}(w)=y_w-2\sum_c y_c$. Finally, the remaining $2\times 2$ system on $\{u_C,v_C\}$ has shift matrix $\bigl(\begin{smallmatrix}-2 & 1\\ 1 & -2\end{smallmatrix}\bigr)$ of determinant~$3\neq 0$ over~$\mathbb{Z}$, uniquely recovering $y_{u_C}$ and~$y_{v_C}$. (This rational independence only distinguishes integer shift vectors and imposes no characteristic restriction on the field~$K$ of Theorem~\ref{thm:basis}.)

\emph{Stage~4 (pigeonhole and padding).} The $L^{2n}$ distinct interfaces have lengths in $\{0,1,\dots,C_G L\}$, so some length $\ell_0\le C_G L$ realizes at least $L^{2n}/(C_G L+1)$ of them. For any prescribed $\ell\ge C_G$, choose $L=\lfloor\ell/C_G\rfloor\ge 1$ (so $\ell_0\le C_G L\le\ell\le 2C_G L$) and prepend the alternating-edge word $P_{\ell-\ell_0}$ on any edge $a_0b_0\in E$. Since $D_{W(x,y)}>0$ on $\{a_0,b_0\}$, Lemma~\ref{lem:altpad}(b) guarantees that all padded words have exact length~$\ell$ and remain pairwise distinct in interface. Therefore $(C_G L+1)a_\ell\ge L^{2n}$; using $C_G L+1\le(C_G+1)L$ and $\ell\le 2C_G L$ proves~(a).

For~(b), every interface in $\mathcal{I}_\ell(G)$ with $\ell\le\lfloor M/2\rfloor$ satisfies $|D|\le 2\ell\le M$ (hence is visible on~$\Omega_M$), and the sets $\mathcal{I}_\ell(G)$ are pairwise disjoint because $\sum_v\Delta(v)=-\ell$. By Theorem~\ref{thm:basis}, their operators are linearly independent in $\Alg_M(K)$, so $\dim_K\Alg_M(K)\ge\sum_{\ell=0}^{\lfloor M/2\rfloor}a_\ell$. For $M\ge 4C_G$, restrict to $\lfloor M/4\rfloor\le\ell\le\lfloor M/2\rfloor$ (at least $\lfloor M/4\rfloor$ terms, each with $\ell\ge C_G$) and apply~(a):
\[
  M^{2n} \;\le\; (8\lfloor M/4\rfloor)^{2n}
  \;\le\; 8^{2n}(C_G+1)(2C_G)^{2n-1}\dim_K\Alg_M(K)
  \;\le\; (C_G+1)(16C_G)^{2n}\dim_K\Alg_M(K). \qedhere
\]
\end{proof}

\section{Concrete witnesses and independent verification}\label{sec:witnesses}

\paragraph{Lean-verified witnesses.}
The module \texttt{PaperY3.Witnesses} formally verifies the following concrete boundary examples:
\begin{enumerate}\setlength{\itemsep}{2pt}
  \item \emph{Distinct schedules, equal interface:} on $P_3$ ($0\text{--}1\text{--}2$), $P=[(0,1),(2,1)]$ and $Q=[(2,1),(0,1)]$ satisfy $P\neq Q$, $\mathcal{I}(P)=\mathcal{I}(Q)=((2,0,2),(-2,2,-2))$, and observational equivalence on all stocks.
  \item \emph{Equal net change, unequal demands, and vanishing cutoff:} on $P_3$, $P=[(0,1),(1,0),(0,1)]$ and $Q=[(1,0),(0,1),(0,1)]$ share net change $\Delta_P=\Delta_Q=(-3,0,0)$ but have demands $D_P=(3,1,0)\neq(3,2,0)=D_Q$. Over every field~$K$, both $T_P$ and $T_Q$ vanish at cutoff $M=3$, and $T_P\neq T_Q$ at exact cutoff $M=4=\min(4,5)$.
  \item \emph{Edge-validity failure:} on $P_3$, the non-edge list $[(0,2)]$ fails execution even from $D_{[(0,2)]}=(2,0,0)$.
  \item \emph{Fixed-stage reserve cancellation counterexample:} the full statement of Proposition~\ref{prop:cancel-ce} on $C_4=K_2\cart K_2$ (pre-cancellation $\mathrm{HV}$ win, universal post-cancellation $\mathrm{HV}$ non-win, and unrestricted $\mathrm{VH}$ win).
\end{enumerate}

\paragraph{Independent Python verifier.}
The standalone, single-threaded, standard-library script \texttt{package/verify.py} checks: (a)~all SHA-256 manifest pins in \texttt{SOURCES.sha256}; (b)~all $1{,}927$ edge-valid words through length~$4$ on $K_2$, $P_3$, and $K_3$, comparing literal execution against interface evaluation on all stocks through mass~$8$, checking composition on all length-$\le 2$ pairs, verifying sharp $\min(|D_P|,|D_Q|)$ cutoffs across all $3{,}244$ distinct interface pairs with both demand masses at most~$4$ ($55+561+2{,}628$ across $K_2,P_3,K_3$), and computing independent $\mathbb{F}_2$ Gaussian-elimination ranks; (c)~exact downward subtraction reconstruction over both $\mathbb{F}_2$ and~$\mathbb{Q}$; (d)~the four-stage lower-bound construction and injective alternating-edge padding on connected ($K_2$, $P_3$) and disconnected ($K_2\sqcup K_2$) graphs; and (e)~all concrete witnesses including exhaustive BFS over all $\mathrm{HV}$-reachable states in Proposition~\ref{prop:cancel-ce}. Optimized execution (\texttt{python3 -O}) is rejected via an explicit \texttt{\_\_debug\_\_} guard.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Graph $G$ & Words ($\le 4$) & Stocks ($|C|\le 8$) & Distinct interfaces & $\mathbb{F}_2$ matrix rank \\
\midrule
$K_2$ & $31$ & $45$ & $29$ & $29$ \\
$P_3$ & $341$ & $165$ & $163$ & $163$ \\
$K_3$ & $1{,}555$ & $165$ & $526$ & $526$ \\
\midrule
Total & $1{,}927$ & --- & $718$ & $718$ \\
\bottomrule
\end{tabular}
\caption{Exact benchmark verification from \texttt{package/verify.py} through word length~$4$ and stock mass~$8$. On every graph, the independent $\mathbb{F}_2$ Gaussian-elimination rank matches the exact count of distinct visible interfaces, confirming Theorem~\ref{thm:basis} in characteristic~$2$.}
\label{tab:verify}
\end{table}

\section{Concluding remarks}\label{sec:conclusion}

Schedule interfaces $(D_P,\Delta_P)$ capture the exact observable content of fixed pebbling schedules at three levels simultaneously: pointwise operational execution and composition, universal linear independence of truncated jump operators over any field~$K$ with exact $\min(|D_P|,|D_Q|)$ separation between distinct interfaces, and exact polynomial growth exponents $\Theta_G(\ell^{2n-1})$ and $\Theta_G(M^{2n})$ for every graph with at least one edge ($n=|V_{\mathrm{ni}}|\ge 2$; for $n=0$, $a_\ell=0$ for $\ell\ge 1$ and $\dim_K\Alg_M(K)=1$). Because the formalization works over arbitrary \texttt{SimpleGraph} types and arbitrary fields~$K$, it handles disconnected graphs, edgeless graphs, empty schedules, and characteristic~$2$ without special-case assumptions.

Two directions remain natural follow-ups: determining the exact leading constants (as functions of~$G$) in $a_\ell\sim c_G\ell^{2n-1}$ and $\dim_K\Alg_M(K)\sim c'_G M^{2n}$, and analyzing the algebraic structure (radical, nilpotency index, and minimal generating sets) of the finite-dimensional algebra $\Alg_M(K)$ itself.

\verification{Every theorem, lemma, proposition, corollary, and concrete witness reported in Table~\ref{tab:overview} is formalized end-to-end in a standalone Lean~4.37.1~\cite{demoura2021} package with Mathlib~v4.37.1 over \texttt{SimpleGraph} (entry point \texttt{PaperY3Audit}, modules \texttt{Basic}, \texttt{Interface}, \texttt{JumpOperators}, \texttt{GrowthUpper}, \texttt{PolynomialGrowth}, and \texttt{Witnesses}). The formal proofs establish all results over arbitrary finite simple graphs and arbitrary fields~$K$, with no \texttt{sorry}, no custom axioms, and no \texttt{native\_decide}. The finite computations in Table~\ref{tab:verify} and the four-stage numerical tests are independently verified by \texttt{package/verify.py} without optimization flags and are properly rejected under \texttt{python3 -O}; these finite checks corroborate the universal Lean theorems and do not replace them.}

\begingroup\footnotesize
\let\oldthebibliography\thebibliography
\renewcommand\thebibliography[1]{\oldthebibliography{#1}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}